\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[left=23mm,right=23mm,top=20mm,bottom=20mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\title{Domination in perforated block grids: structural extensions of the Sierpinski carpet graph (OEIS A291775)}
\author{Timur Bakhodirkhodzhaev}
\date{30 November 2026; revised 3 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We study finite induced lattice graphs obtained by replacing occupied coarse lattice points with disjoint eight-vertex rings of 3-by-3 squares with their centers removed. The finite Sierpinski carpet is a special case. For full coarse rectangles of dimensions \(w,h\ge3\), both domination numbers are \(2wh+1\) if \(|w-h|\le1\) and \(2wh+2\) otherwise. A staircase criterion determines both minima for framed masks with unique diagonal extrema. We give an exact row-transfer algorithm for arbitrary finite masks and construct connected complete-frame masks of fixed coarse width 11 with \(i-\gamma\ge\lceil n/2\rceil-2\). The proofs combine incidence counting, local rigidity and finite certificates.
\end{abstract}
\section*{1. Definitions and scope}
Let \(T=\{0,1,2\}^{2}\setminus\{(1,1)\}\). For a finite set \(H\subseteq\mathbb Z^2\) of coarse cells, set \(B=|H|\) and
\[
 V(H)=\{(3a+u,3b+v):(a,b)\in H,\ (u,v)\in T\}.
\]
The graph \(G(H)\) has vertex set \(V(H)\), with two distinct vertices adjacent precisely when their Manhattan distance is one. Coordinates increase eastwards and southwards. Each block contains eight vertices; adjacent coarse blocks share no vertices and have three fine edges across their common side.

For a finite graph \(G=(V,E)\), let \(N[v]\) denote the closed neighborhood of \(v\). A set \(D\subseteq V\) dominates \(G\) when \(N[v]\cap D\ne\varnothing\) for every \(v\in V\). It is independent when no two of its vertices are adjacent. Define
\[
 \gamma(G)=\min_{D\text{ dominating}}|D|,
 \qquad i(G)=\min_{D\text{ independent dominating}}|D|.
\]
Write \(c_o(G)\), \(c_i(G)\) for the numbers of subsets attaining these respective minima, not symmetry orbits. A port is a side midpoint in a block. A framed mask is a subset of \(R_{w,h}=\{0,\ldots,w-1\}\times\{0,\ldots,h-1\}\) containing its entire boundary; a full rectangle is \(H=R_{w,h}\). Unless otherwise stated, a framed mask has \(w,h\ge3\). A source has neither a west nor a north neighbor in \(H\); a sink has neither an east nor a south neighbor. Let \(s,t\) count sources and sinks, and \(s',t'\) count them after reflecting one coordinate.

The original carpet at level \(k\ge2\) has \(\gamma=i=2\cdot8^{k-1}+2\); the level-one graph is the eight-cycle \(C_8\), of minimum size \(3\). The known carpet formula motivates the more general family considered here.

\section*{2. Proof methods}
The structural lower bound counts incidences between selected vertices and ports. This is stronger than treating all vertices alike because each selected vertex covers at most two ports.

Let \(\mathcal P\) be the set of all \(4B\) ports. For a dominating set \(D\), define
\[
 a(D)=\sum_{q\in D}(2-|N[q]\cap\mathcal P|),\quad
 e(D)=\sum_{p\in\mathcal P}(|N[p]\cap D|-1).
\]
Every corner covers two ports. A selected midpoint covers itself and its facing midpoint in the neighboring block, if that block exists. Thus \(a(D)\) counts selected exposed midpoints, not midpoints whose facing vertex merely happens to be unselected. Both terms are nonnegative. Double-counting selected-vertex/port incidences gives
\[
 2|D|-4B=a(D)+e(D).
\]
In particular \(|D|\ge2B\).

For a complete frame the following boundary argument strengthens the bound. On the top side, if there is neither a selected midpoint on the top boundary (or either of its two perpendicular extreme-corner midpoints) nor excess coverage of a top midpoint or a seam midpoint in the strip below, each top block has exactly one selected top corner. Indeed, the top midpoint must be dominated by one of its two neighboring corners, and two such corners would give excess coverage. The northwest corner of the first block has no external neighbor and neither incident boundary midpoint is selected, so it must itself be selected. The northeast corner of the last block is forced in the same way. At a left-to-right change, neither facing corner at the seam is selected, so both facing midpoints immediately below must be selected. This covers a port twice, a contradiction. Reflect or transpose for the other three sides. A selected exposed midpoint witnesses at most two sides, and two only at an extreme corner. The four surplus-support sets are disjoint (top and bottom seam strips at fine rows \(1,3h-2\), with columns \(2,\ldots,3w-3\) not congruent to \(1\) modulo three; the left and right strips are their transposes, with the corresponding exterior midpoints). Hence \(4\le 2a(D)+e(D)\). The defect sum is even, giving \(|D|\ge2B+1\). Call a dominating set of size $2B+1$ tight. For a tight set, \(a(D)=2\) and \(e(D)=0\), and the two exposed midpoints lie at opposite extreme corners.

To describe the resulting rigidity, write \(z_N,z_E,z_S,z_W\) for the selection totals on a port and its facing port, with an absent endpoint contributing zero. In the tight case each port is dominated exactly once, so each \(z\) is a bit. Summing the four port equations in opposite pairs yields
\[
 z_N+z_S=z_E+z_W.
\]
Here a face is active when its total is one. In a complete coarse square, the four fine corners nearest the common junction are all excluded if exactly three of the four shared faces are active: each corner touches an active face, so selecting it would cover a port twice. Any remaining possible dominator of one of these four corners is a midpoint on one of the four shared faces. Each of the three active faces contributes one selected midpoint, and each such midpoint covers just one of these four corners. This cannot dominate all four corners. Thus exactly three active shared faces are impossible.

The same balance and exclusion rules hold on the entire bounding coarse rectangle, including deleted blocks. An absent block has all incident face totals zero: any selected port facing a hole would be an additional exposed port, forbidden once the two boundary defects are spent. Any unit coarse square with an absent block consequently has at least two zero edges. This extension to missing blocks is important for the aspect-ratio theorem.

\paragraph{Routing induction.}
Normalize one selected exterior port to the west port of block $(0,0)$ by reflecting or transposing the rectangle. All other west and north boundary faces are inactive. Except at the opposite extreme block, east and south exterior faces are also inactive. At $(0,0)$, west is one and north is zero. Balance forces south one and east zero. At $(0,1)$, north is one and west zero, so east is one and south zero. In general suppose these two patterns hold at $(j,j)$ and $(j,j+1)$. The unit square with upper left corner $(j,j)$ has upper horizontal edge zero, lower horizontal edge one and left vertical edge one. The no-three rule forces the right vertical edge zero. Thus at $(j+1,j+1)$ west is one and north zero, which again forces south one and east zero. If the next block $(j+1,j+2)$ is within the rectangle, apply the rule to the square with upper left corner $(j,j+1)$: its top horizontal and right vertical edges are one, its left vertical edge is zero, so its bottom horizontal edge is zero. Balance now gives north/east active at $(j+1,j+2)$. This proves both alternating patterns by induction as long as their indices are in range. Every visited block exists because its face totals are nonzero.

If $h<w$, the forced south face of $(h-1,h-1)$ would be an exposed port not at the opposite extreme. If $h>w+1$, the forced east face of $(w-1,w)$ would have the same defect. Both are impossible. Hence in the normalized orientation $h=w$ or $h=w+1$. The argument uses a necessary condition on any tight cover, including nonindependent covers; it does not assume the path is the only active component. The switch interval is derived in Section 3.

For the occupied fine row \(U_r\subseteq\{0,\ldots,3w-1\}\), let \(S_r\subseteq U_r\) be the chosen columns. Put \(S_{-1}=P_{-1}=\varnothing\), and let \(P_r\) contain columns still undominated after selecting through row \(r\). A transition from \((S_{r-1},P_{r-1})\) chooses \(S_r\) with \(P_{r-1}\subseteq S_r\) and
\[
 P_r=U_r\setminus(S_{r-1}\cup S_r\cup(S_r-1)\cup(S_r+1)).
\]
Here \(S\pm1=\{x\pm1:x\in S\}\). In independent mode also require \(S_r\cap(S_r+1)=\varnothing\) and \(S_r\cap S_{r-1}=\varnothing\). Pending columns must exist in the following occupied row; at the last row require \(P_r=\varnothing\).

A state stores the least prefix cardinality and the number of prefixes of that cardinality. A legal transition adds \(|S_r|\) to the cost; on ties sum the multiplicities. More expensive prefixes with the same state cannot improve any continuation. Every selected vertex subset determines one row sequence, and the pending-row condition is equivalent to domination. Thus terminal minimization and summation count exactly the optimum subsets, without counting one subset twice.

For finite separation examples, we combined direct original-graph witnesses, integer optimization, a port-budget SAT encoding with independently checked RUP refutations, and exact min-sum decision-diagram elimination. The formal elimination certificate proves local factor identities and accounts for every original factor exactly once; its semantic bridge proves the lower bound for actual selected vertex sets.

\section*{3. Structural classification}
\subsection*{General bounds and exact framed families}
\textbf{Theorem 1 (general bounds).} For every finite \(H\),

\[
2B\leq\gamma(G(H))\leq i(G(H))\leq 2B+\min(s+t,s'+t').
\]
The lower bound follows because there are 4B ports and every selected vertex covers at most two of them. For the upper bound select the two diagonal corners (0,2),(2,0) per block. Add (0,0) at each source and (2,2) at each sink in that orientation. The only initially uncovered corners are precisely those lacking the corresponding predecessor or successor. All selected diagonal corners are independent, including across block seams. At a source the added northwest corner has no west or north neighbor outside its block; its two adjacent midpoints inside the block are unselected. The analogous statement holds for an added southeast corner at a sink. Thus the enlarged set remains independent. Reflection gives the second upper bound.

\textbf{Theorem 2 (framed bounds).} For a complete frame, \(\gamma\ge2B+1\). If both pairs of opposite extreme corners contain a blocked corner (the inward diagonal block is missing), $\gamma\geq 2B+2$. Normalize a deficient blocked corner to the origin with its west port selected. Then \(z_W=1,z_N=0\) forces \(z_S=1,z_E=0\). In the block immediately below, \(z_N=1\) while both west and east faces have absent neighbors. Selecting a port on either would create a third exposed selected midpoint, so \(z_W=z_E=0\), contradicting balance. When min(s+t,s'+t')=2, the independent construction matches the lower bound, giving $\gamma=i=2B+2$.

Example: odd-by-odd frames of dimensions 2r+1 and 2s+1, $r,s\geq2$, with a subset of odd-odd interior cells deleted including \((1,1)\) and \((w-2,1)\), give a nonrecursive family of exact masks. Every remaining interior cell has at least one predecessor and at least one successor: if its first coordinate is even, its north and south neighbors are retained; if its second coordinate is even, its west and east neighbors are retained; while a remaining odd-odd cell has only even-coordinate neighbors. Along the boundary the complete frame supplies the same property except at the two extreme corners. Hence \(s+t=2\). There are \(rs\) odd-odd interior cells, two forced deletions and \(2^{rs-2}\) choices of the other deletions. On a 5-by-5 mask deleting all four odd-odd cells the optimum is 44; deleting only the two top blockers gives 48.

\subsection*{Elongated complete frames}
For every complete framed mask with $w,h\ge3$ and $|w-h|>1$, the routing induction gives $\gamma\ge2B+2$, regardless of the arrangement of the holes or the number of monotone extrema. If $\min(s+t,s'+t')=2$, the diagonal independent construction gives equality $\gamma=i=2B+2$.

\subsection*{All full rectangles}
\textbf{Theorem 3 (rectangles).} For all full coarse rectangles \(w,h\ge3\),

\[
\gamma=i=\begin{cases}2wh+1,& |w-h|\leq 1,\\2wh+2,&\text{otherwise}.\end{cases}
\]
The tight-budget staircase can meet the opposite extreme corner only if the dimensions differ by at most one. For near-squares an explicit alternating staircase modification of the diagonal cover supplies an independent cover of size 2wh+1. For elongated rectangles the general upper construction and the stronger staircase lower bound agree.

Examples: $3\times3\mapsto19$, $3\times4\mapsto25$, $3\times5\mapsto32$, $4\times4\mapsto33$, and $4\times6\mapsto50$.

\subsection*{Exact framed-mask recognition with unique extrema}
\textbf{Theorem 4 (staircase criterion).} Suppose a complete frame has exactly one source and one sink in each diagonal orientation. The minimum is either 2B+1 or 2B+2, and ordinary and independent minima coincide. The smaller value occurs if and only if one of the four normalized staircase orientations is admissible.

Test the identity, reflection of one coordinate, transposition, and their composition (with coordinates renormalized into the bounding rectangle). In each orientation require \(h=w\) or \(h=w+1\). Put \(L=w+h-1\), and let \(P_{2j}=(j,j)\), \(P_{2j+1}=(j,j+1)\), for indices in \(0,\ldots,L-1\). Every \(P_\ell\) must belong to \(H\). Define its before and after supports by
\[
\begin{array}{c|cc}
 & b_\ell & a_\ell\\ \hline
 P_{2j}   & (j,j-1)&(j+1,j)\\
 P_{2j+1} & (j-1,j+1)&(j,j+2)
\end{array}
\]
and
\[
 \ell_-=\max(\{0\}\cup\{\ell:0\le\ell<L,\ b_\ell\notin H\}),\quad
 \ell_+=\min(\{L-1\}\cup\{\ell:0\le\ell<L,\ a_\ell\notin H\}).
\]
The orientation succeeds precisely when \(\ell_-\le\ell_+\).

For necessity, normalize the selected top corner port to the west port of \(P_0\). The balance and three-active-face obstruction force west/south active on even blocks and north/east active on odd blocks, successively along the staircase. Absent blocks have no active incident face because the two exterior defects have already been spent. Each internal path edge has exactly one selected endpoint; each path block must select at least one of its two active ports. To justify the local requirement, consider an even path block \((j,j)\), whose west and south faces are active. Its southwest corner and the two other corners incident with these faces cannot be selected. The southwest corner's two possible external corner neighbors, when present, belong to the preceding and following path blocks; the active shared face excludes each of them. At a boundary the corresponding neighbor is absent. Thus at least one of the block's west and south midpoints must be selected. The odd case is the rotated argument at the northeast corner (the north and east faces are active). This proves \(I_\ell+O_\ell\ge1\) without any assumption of independence. Write $I_\ell,O_\ell\in\{0,1\}$ for the selected incoming and outgoing endpoints within $P_\ell$. The boundary values are $I_0=O_{L-1}=1$, and $O_\ell+I_{\ell+1}=1$ for every internal path seam. Every block has $I_\ell+O_\ell\ge1$. Summing gives $\sum_\ell(I_\ell+O_\ell)=L+1$, so exactly one block has both. Moreover $I_\ell=0$ forces $O_\ell=1$ and hence $I_{\ell+1}=0$. Equivalently a one in the outgoing sequence propagates forwards. Thus there is exactly one block \(P_k\) selecting both, with incoming ports selected for indices \(\ell\le k\) and outgoing ports for \(\ell\ge k\). For an even block, its northwest corner has the incoming west port as one possible dominator and the southwest corner of the block \(b_\ell=(j,j-1)\) as the only possible external dominator outside the path. Its north port is inactive and the western neighboring corner on the path is excluded. Likewise the southeast corner requires either the outgoing south port or the neighboring corner across the east face, namely the southwest corner of \(a_\ell=(j+1,j)\). In the odd block the corresponding alternatives are the north port or the northeast corner of \(b_\ell=(j-1,j+1)\), and the east port or the northeast corner of \(a_\ell=(j,j+2)\). Thus if \(b_\ell\) is absent one must select \(I_\ell\), and if \(a_\ell\) is absent one must select \(O_\ell\). This gives the two inequalities defining the interval.

Conversely choose any \(k\in[\ell_-,\ell_+]\). Begin with the diagonal pattern (northeast and southwest corners in every block). On each even path block retain its northeast corner, and on each odd path block retain its southwest corner. Select the incoming midpoint exactly for \(\ell\le k\) and the outgoing midpoint exactly for \(\ell\ge k\).

Here is the complete coverage check. In an even block the retained northeast corner covers the two inactive ports (north and east). Each active port is covered by its selected endpoint, either in the block or across its seam. The southwest corner is covered by at least one selected midpoint of the block. The northwest corner is covered by the incoming port if selected, otherwise by the southwest corner of \(b_\ell\), which exists by the switch condition. The southeast corner is covered by the outgoing port if selected, otherwise by the southwest corner of \(a_\ell\). In an odd block, interchange the roles: the southwest corner covers the inactive west and south ports; the northeast corner is covered by a selected midpoint, and the northwest and southeast corners are covered respectively by the incoming/outgoing port or the northeast corner of their before/after support. The support blocks are off the path, so their two diagonal corners are retained. The retained corners are themselves selected. This accounts for all eight vertices of every path block.

Off the path, the two selected diagonal corners dominate all four ports and themselves. An unselected northwest corner is dominated by the northeast corner of a western predecessor or the southwest corner of a northern predecessor; an unselected southeast corner uses the southwest corner to the east or northeast corner to the south. By the unique source and sink condition, such a predecessor or successor exists unless the block is an extreme path endpoint. Removing the southwest corner of an even path block could affect an external northwest corner to its south or an external southeast corner to its west, but both neighbors, when present, are path neighbors. Removing the northeast corner of an odd path block similarly affects only its northern and eastern path neighbors. Therefore no off-path corner loses a dominator.

Finally, the original diagonal corners are independent. Retained corners on the path are not incident with the selected midpoints in their blocks. The only possible selected-midpoint adjacency across blocks would be the two facing endpoints of one seam, but exactly one is selected. Across a seam, a midpoint is adjacent only to its facing midpoint, not to a corner in the other block. Thus the new cover is independent. There are two selected vertices per block except three at \(P_k\), giving size \(2B+1\). Figure~\ref{fig:staircase} shows the construction for \(w=h=3\) and \(k=2\). Undo the coordinate transformation. If every orientation fails, necessity rules out \(2B+1\) and the diagonal construction gives an independent cover of size \(2B+2\).

\begin{figure}[htbp]\centering
\setlength{\unitlength}{1mm}\begin{picture}(54,54)
\linethickness{0.25pt}
\put(0,36){\framebox(18,18){}}
\put(0,18){\framebox(18,18){}}
\put(0,0){\framebox(18,18){}}
\put(18,36){\framebox(18,18){}}
\put(18,18){\framebox(18,18){}}
\put(18,0){\framebox(18,18){}}
\put(36,36){\framebox(18,18){}}
\put(36,18){\framebox(18,18){}}
\put(36,0){\framebox(18,18){}}
\put(3,51){\line(1,0){6}}
\put(3,51){\line(0,-1){6}}
\put(3,45){\line(0,-1){6}}
\put(3,39){\line(1,0){6}}
\put(3,39){\line(0,-1){6}}
\put(3,33){\line(1,0){6}}
\put(3,33){\line(0,-1){6}}
\put(3,27){\line(0,-1){6}}
\put(3,21){\line(1,0){6}}
\put(3,21){\line(0,-1){6}}
\put(3,15){\line(1,0){6}}
\put(3,15){\line(0,-1){6}}
\put(3,9){\line(0,-1){6}}
\put(3,3){\line(1,0){6}}
\put(9,51){\line(1,0){6}}
\put(9,39){\line(1,0){6}}
\put(9,39){\line(0,-1){6}}
\put(9,33){\line(1,0){6}}
\put(9,21){\line(1,0){6}}
\put(9,21){\line(0,-1){6}}
\put(9,15){\line(1,0){6}}
\put(9,3){\line(1,0){6}}
\put(15,51){\line(1,0){6}}
\put(15,51){\line(0,-1){6}}
\put(15,45){\line(1,0){6}}
\put(15,45){\line(0,-1){6}}
\put(15,39){\line(1,0){6}}
\put(15,39){\line(0,-1){6}}
\put(15,33){\line(1,0){6}}
\put(15,33){\line(0,-1){6}}
\put(15,27){\line(1,0){6}}
\put(15,27){\line(0,-1){6}}
\put(15,21){\line(1,0){6}}
\put(15,21){\line(0,-1){6}}
\put(15,15){\line(1,0){6}}
\put(15,15){\line(0,-1){6}}
\put(15,9){\line(1,0){6}}
\put(15,9){\line(0,-1){6}}
\put(15,3){\line(1,0){6}}
\put(21,51){\line(1,0){6}}
\put(21,51){\line(0,-1){6}}
\put(21,45){\line(0,-1){6}}
\put(21,39){\line(1,0){6}}
\put(21,39){\line(0,-1){6}}
\put(21,33){\line(1,0){6}}
\put(21,33){\line(0,-1){6}}
\put(21,27){\line(0,-1){6}}
\put(21,21){\line(1,0){6}}
\put(21,21){\line(0,-1){6}}
\put(21,15){\line(1,0){6}}
\put(21,15){\line(0,-1){6}}
\put(21,9){\line(0,-1){6}}
\put(21,3){\line(1,0){6}}
\put(27,51){\line(1,0){6}}
\put(27,39){\line(1,0){6}}
\put(27,39){\line(0,-1){6}}
\put(27,33){\line(1,0){6}}
\put(27,21){\line(1,0){6}}
\put(27,21){\line(0,-1){6}}
\put(27,15){\line(1,0){6}}
\put(27,3){\line(1,0){6}}
\put(33,51){\line(1,0){6}}
\put(33,51){\line(0,-1){6}}
\put(33,45){\line(1,0){6}}
\put(33,45){\line(0,-1){6}}
\put(33,39){\line(1,0){6}}
\put(33,39){\line(0,-1){6}}
\put(33,33){\line(1,0){6}}
\put(33,33){\line(0,-1){6}}
\put(33,27){\line(1,0){6}}
\put(33,27){\line(0,-1){6}}
\put(33,21){\line(1,0){6}}
\put(33,21){\line(0,-1){6}}
\put(33,15){\line(1,0){6}}
\put(33,15){\line(0,-1){6}}
\put(33,9){\line(1,0){6}}
\put(33,9){\line(0,-1){6}}
\put(33,3){\line(1,0){6}}
\put(39,51){\line(1,0){6}}
\put(39,51){\line(0,-1){6}}
\put(39,45){\line(0,-1){6}}
\put(39,39){\line(1,0){6}}
\put(39,39){\line(0,-1){6}}
\put(39,33){\line(1,0){6}}
\put(39,33){\line(0,-1){6}}
\put(39,27){\line(0,-1){6}}
\put(39,21){\line(1,0){6}}
\put(39,21){\line(0,-1){6}}
\put(39,15){\line(1,0){6}}
\put(39,15){\line(0,-1){6}}
\put(39,9){\line(0,-1){6}}
\put(39,3){\line(1,0){6}}
\put(45,51){\line(1,0){6}}
\put(45,39){\line(1,0){6}}
\put(45,39){\line(0,-1){6}}
\put(45,33){\line(1,0){6}}
\put(45,21){\line(1,0){6}}
\put(45,21){\line(0,-1){6}}
\put(45,15){\line(1,0){6}}
\put(45,3){\line(1,0){6}}
\put(51,51){\line(0,-1){6}}
\put(51,45){\line(0,-1){6}}
\put(51,39){\line(0,-1){6}}
\put(51,33){\line(0,-1){6}}
\put(51,27){\line(0,-1){6}}
\put(51,21){\line(0,-1){6}}
\put(51,15){\line(0,-1){6}}
\put(51,9){\line(0,-1){6}}
\put(3,51){\makebox(0,0){$\circ$}}
\put(3,45){\makebox(0,0){$\bullet$}}
\put(3,39){\makebox(0,0){$\circ$}}
\put(3,33){\makebox(0,0){$\circ$}}
\put(3,27){\makebox(0,0){$\circ$}}
\put(3,21){\makebox(0,0){$\bullet$}}
\put(3,15){\makebox(0,0){$\circ$}}
\put(3,9){\makebox(0,0){$\circ$}}
\put(3,3){\makebox(0,0){$\bullet$}}
\put(9,51){\makebox(0,0){$\circ$}}
\put(9,39){\makebox(0,0){$\circ$}}
\put(9,33){\makebox(0,0){$\bullet$}}
\put(9,21){\makebox(0,0){$\circ$}}
\put(9,15){\makebox(0,0){$\circ$}}
\put(9,3){\makebox(0,0){$\circ$}}
\put(15,51){\makebox(0,0){$\bullet$}}
\put(15,45){\makebox(0,0){$\circ$}}
\put(15,39){\makebox(0,0){$\circ$}}
\put(15,33){\makebox(0,0){$\circ$}}
\put(15,27){\makebox(0,0){$\circ$}}
\put(15,21){\makebox(0,0){$\circ$}}
\put(15,15){\makebox(0,0){$\bullet$}}
\put(15,9){\makebox(0,0){$\circ$}}
\put(15,3){\makebox(0,0){$\circ$}}
\put(21,51){\makebox(0,0){$\circ$}}
\put(21,45){\makebox(0,0){$\circ$}}
\put(21,39){\makebox(0,0){$\bullet$}}
\put(21,33){\makebox(0,0){$\circ$}}
\put(21,27){\makebox(0,0){$\bullet$}}
\put(21,21){\makebox(0,0){$\circ$}}
\put(21,15){\makebox(0,0){$\circ$}}
\put(21,9){\makebox(0,0){$\circ$}}
\put(21,3){\makebox(0,0){$\bullet$}}
\put(27,51){\makebox(0,0){$\circ$}}
\put(27,39){\makebox(0,0){$\circ$}}
\put(27,33){\makebox(0,0){$\circ$}}
\put(27,21){\makebox(0,0){$\bullet$}}
\put(27,15){\makebox(0,0){$\circ$}}
\put(27,3){\makebox(0,0){$\circ$}}
\put(33,51){\makebox(0,0){$\bullet$}}
\put(33,45){\makebox(0,0){$\circ$}}
\put(33,39){\makebox(0,0){$\circ$}}
\put(33,33){\makebox(0,0){$\bullet$}}
\put(33,27){\makebox(0,0){$\circ$}}
\put(33,21){\makebox(0,0){$\circ$}}
\put(33,15){\makebox(0,0){$\circ$}}
\put(33,9){\makebox(0,0){$\bullet$}}
\put(33,3){\makebox(0,0){$\circ$}}
\put(39,51){\makebox(0,0){$\circ$}}
\put(39,45){\makebox(0,0){$\circ$}}
\put(39,39){\makebox(0,0){$\bullet$}}
\put(39,33){\makebox(0,0){$\circ$}}
\put(39,27){\makebox(0,0){$\circ$}}
\put(39,21){\makebox(0,0){$\bullet$}}
\put(39,15){\makebox(0,0){$\circ$}}
\put(39,9){\makebox(0,0){$\circ$}}
\put(39,3){\makebox(0,0){$\circ$}}
\put(45,51){\makebox(0,0){$\circ$}}
\put(45,39){\makebox(0,0){$\circ$}}
\put(45,33){\makebox(0,0){$\circ$}}
\put(45,21){\makebox(0,0){$\circ$}}
\put(45,15){\makebox(0,0){$\circ$}}
\put(45,3){\makebox(0,0){$\bullet$}}
\put(51,51){\makebox(0,0){$\bullet$}}
\put(51,45){\makebox(0,0){$\circ$}}
\put(51,39){\makebox(0,0){$\circ$}}
\put(51,33){\makebox(0,0){$\bullet$}}
\put(51,27){\makebox(0,0){$\circ$}}
\put(51,21){\makebox(0,0){$\circ$}}
\put(51,15){\makebox(0,0){$\bullet$}}
\put(51,9){\makebox(0,0){$\circ$}}
\put(51,3){\makebox(0,0){$\circ$}}
\end{picture}
\caption{A tight independent cover of the full \(3\)-by-\(3\) coarse rectangle, with switch index \(k=2\). The 19 filled vertices form the selected set; empty circles are unselected vertices. Boxes delimit coarse blocks.}\label{fig:staircase}\end{figure}

Testing the four orientations takes \(O(B)\) expected hash-set operations; this counts set lookups, not their bit complexity. The full-rectangle theorem is a special case.

\section*{4. Arbitrary masks, counterexamples and unbounded separation}
\subsection*{Beyond unique extrema}
Call an orientation good if its only source is the northwest extreme and its only sink the southeast extreme. A raw threshold tests only the aspect ratio, path membership and switch interval, not the extrema. In a complete frame, a good orientation with a feasible raw threshold implies $\gamma=i=2B+1$. If all four raw thresholds fail and at least one good orientation exists, $\gamma=i=2B+2$. An interior block missing its north, west and east neighbors prohibits the tight budget: its three exposed midpoints cannot be selected, because the two exterior defects have already been spent. Its northwest and northeast corners have no external neighbors and cannot be dominated by a selected midpoint, so both corners must be selected. This covers the north midpoint twice, contrary to exact port coverage. These results extend the framed-mask recognition theorem without claiming a complete structural formula for arbitrary holes. The hypothesis on the extrema cannot be omitted: the 9x9 mask excluding (6,1),(5,2),(7,2) has B=78 and gamma=i=159; its exact finite RUP lower and original independent witness are proved by the finite refutation and explicit independent witness supplied below.

\subsection*{Exact finite algorithm}
\textbf{Theorem 5 (exact transfer).} For every finite coarse mask in a nonnegative \(w\)-by-\(h\) box with \(h>0\), the executable row transfer returns a pair (k,c), where k is the exact minimum and c is the number of minimizing original-graph subsets, for ordinary or independent mode. No frame or connectivity assumption is required. The semantic theorem proves witness existence, a lower bound against all feasible sets, and exact cardinality of the optimum family. This is an exact algorithm, not a universal closed-form expression or a polynomial-time claim for varying width.

The accompanying \emph{reader-replay.py} implements this recurrence in standard-library Python and reproduces the eight-block example below and narrow-strip fixed points.

\subsection*{An eight-block separation}
Let H be the eight coarse points \{(0,0),(0,1),(1,1),(1,2),(2,0),(2,1),(2,2),(3,1)\}. Its induced graph has 64 vertices. Coordinates are transposed relative to the accompanying finite certificate. Figure~\ref{fig:gapmask} displays the mask, not a selected dominating set.
\begin{figure}[htbp]\centering
\setlength{\unitlength}{1mm}\begin{picture}(48,36)
\put(0,24){\framebox(11.5,11.5){\(0,0\)}}
\put(0,12){\framebox(11.5,11.5){\(0,1\)}}
\put(12,12){\framebox(11.5,11.5){\(1,1\)}}
\put(12,0){\framebox(11.5,11.5){\(1,2\)}}
\put(24,24){\framebox(11.5,11.5){\(2,0\)}}
\put(24,12){\framebox(11.5,11.5){\(2,1\)}}
\put(24,0){\framebox(11.5,11.5){\(2,2\)}}
\put(36,12){\framebox(11.5,11.5){\(3,1\)}}
\end{picture}\caption{The exact eight-block separation mask, with coarse coordinates. Each square represents eight fine vertices; blanks are absent blocks.}\label{fig:gapmask}\end{figure}
Exactly

\[
\gamma=19,\quad c_o=147;\qquad i=20,\quad c_i=3834.
\]
The row-transfer recurrence yields both optimum pairs, including the lower bounds and multiplicities. A disjoint union of n separated translated copies has gamma=19n and i=20n, by component additivity.

The supplementary finite census examined all 533 free connected polyominoes through eight cells (up to translation, rotation and reflection): none through seven exhibited a gap; three eight-cell shapes did. This minimality statement is based on exact finite enumeration and independent replays, not a separately formalized exhaustive enumeration theorem.

\subsection*{Separation with a complete frame}
Let M be the complete coarse 7x8 perimeter plus nine cells \{(1,2), (2,2), (2,4), (3,2), (3,3), (3,4), (3,5), (4,3), (4,4)\}. This connected mask has 35 blocks and 280 fine vertices. Exactly $\gamma=74$ and $i=75$.

The upper bounds are witnessed explicitly below. In fine row \(y=0,\ldots,23\), encode the selected columns by the integer \(\sum_{x\ {\rm selected}}2^x\). The following two lists, read consecutively by rows, give subsets of the original graph; direct neighborhood inspection verifies domination and, for the second list, independence.

\textit{Ordinary (74)}:
\begin{quote}\ttfamily
1198370, 8, 299601, 1048580\\
0, 262145, 1050916, 0\\
262729, 1067012, 0, 266753\\
1065540, 2112, 270593, 1049604\\
2048, 262657, 1048580, 262144\\
524289, 149796, 1048576, 299593
\end{quote}
\textit{Independent (75)}:
\begin{quote}\ttfamily
1198373, 0, 299593, 1048580\\
0, 262145, 1050916, 0\\
262729, 1067012, 4096, 270849\\
1050948, 16384, 266817, 1050628\\
0, 264705, 1048580, 0\\
262145, 1198372, 0, 1348169
\end{quote}

For the lower bounds use one Boolean variable \(x_v\) per fine vertex. For a required dominated vertex \(u\) introduce a factor \(f_u=0\) if \(\sum_{v\in N[u]}x_v\ge1\), and \(f_u=281\) otherwise. In independent mode also introduce \(g_{uv}=281\) when both endpoints of an edge are selected and zero otherwise. The total objective is \(\sum_v x_v+\sum_u f_u+\sum_{uv}g_{uv}\), omitting the edge factors in ordinary mode. Every feasible set has objective at most 280, and an infeasible one has objective at least 281.

A finite elimination certificate represents these functions by binary decision diagrams. To eliminate a variable, sum all factors depending on it and replace them by the pointwise minimum over its two values. Factors not depending on it remain unchanged. The identity \(\min_x(F(x,y)+G(y))=\min_x F(x,y)+G(y)\) proves by induction that the final constant is the original minimum. For the certificates used here, each input factor occurs exactly once, and the sum and minimum identities are checked at each elimination step. The final constants for the full graph are 74 and 75. For the interface relaxation in the next theorem, omit only the three domination factors at the indicated interface; the independent minimum is still 75. These minima are obtained by finite computation.

An alternative certificate uses only propositional logic. For a relaxed set \(R\) of vertices, put \(b_p=0\) on ports in \(R\) and \(b_p=1\) on the other ports. With \(a(D)\) as before and \(e_R(D)=\sum_p(|N[p]\cap D|-b_p)\), the incidence identity becomes
\[
 2|D|=4B-|\mathcal P\cap R|+a(D)+e_R(D).
\]
Thus a set of size at most \(2B+d\) implies a budget of at most \(2d+|\mathcal P\cap R|\) on the two nonnegative defect and excess terms. Encode domination as a positive clause for each required closed neighborhood and independence by a negative pair clause for each edge. Introduce a Boolean indicator for every threshold of excess at every port; each subset of that many selected neighbors forces its indicator to be true. Count these indicators and the exposed-port selection bits by a unary threshold counter: threshold \(j\) after item \(i\) is forced whenever the threshold was already reached or item \(i\) raises threshold \(j-1\). Prohibit the first threshold above the budget. Any genuine cover within budget extends to a satisfying assignment by using its true threshold values. Hence unsatisfiability implies the required lower bound.

The accompanying solver-free \emph{reader-rup.py} reconstructs this formula from the original graph and verifies the archived refutation clause by clause. Each added clause is accepted only if assuming its negation and applying unit propagation yields a contradiction; the final added clause is empty. The certificate for the ordinary frame excludes size \(73\) and below, and the relaxed independent certificate excludes size \(74\) and below. The latter also excludes that size in the unrelaxed graph. A third certificate excludes size \(158\) and below in the \(9\)-by-\(9\) residual example. Together with the explicit witnesses these prove the respective finite minima. Either certificate verifies the finite lower bounds.

\subsection*{Connected fixed-width family with unbounded gap}
\textbf{Theorem 6 (unbounded gap at fixed width).} For \(n\ge1\), use the complete frame of [0,10] x [0,10n+1]. Place the copy M\_j=M+(2,2+10j) for j=0,...,n-1 and add connector (1,3+10j). The resulting coarse mask \(H_n\) is connected, has width \(11\), height \(10n+2\), and \(56n+22\) blocks. Its fine graph has width \(33\) and height \(3(10n+2)\). Each module has exactly one coarse adjacency to its exterior, across the west face of its block (0,1).

A finite interface lemma states that any independent subset \(D\subseteq V(M)\) dominating every fine vertex of \(G(M)\) except possibly R=\{(0,3),(0,4),(0,5)\} must have size at least 75. This allows arbitrary external assistance on the interface. An ordinary cover of size 74 containing (0,5) exists. The witness above gives the ordinary assertion; the interface lower bound is the finite elimination identity described in the preceding section. Figure~\ref{fig:family} shows the exact family for \(n=2\).
\begin{figure}[htbp]\centering
\setlength{\unitlength}{1mm}\begin{picture}(33,66)
\put(0,63){\rule{2.6mm}{2.6mm}}
\put(0,60){\rule{2.6mm}{2.6mm}}
\put(0,57){\rule{2.6mm}{2.6mm}}
\put(0,54){\rule{2.6mm}{2.6mm}}
\put(0,51){\rule{2.6mm}{2.6mm}}
\put(0,48){\rule{2.6mm}{2.6mm}}
\put(0,45){\rule{2.6mm}{2.6mm}}
\put(0,42){\rule{2.6mm}{2.6mm}}
\put(0,39){\rule{2.6mm}{2.6mm}}
\put(0,36){\rule{2.6mm}{2.6mm}}
\put(0,33){\rule{2.6mm}{2.6mm}}
\put(0,30){\rule{2.6mm}{2.6mm}}
\put(0,27){\rule{2.6mm}{2.6mm}}
\put(0,24){\rule{2.6mm}{2.6mm}}
\put(0,21){\rule{2.6mm}{2.6mm}}
\put(0,18){\rule{2.6mm}{2.6mm}}
\put(0,15){\rule{2.6mm}{2.6mm}}
\put(0,12){\rule{2.6mm}{2.6mm}}
\put(0,9){\rule{2.6mm}{2.6mm}}
\put(0,6){\rule{2.6mm}{2.6mm}}
\put(0,3){\rule{2.6mm}{2.6mm}}
\put(0,0){\rule{2.6mm}{2.6mm}}
\put(3,63){\rule{2.6mm}{2.6mm}}
\put(3,54){\rule{1.4mm}{1.4mm}}
\put(3,24){\rule{1.4mm}{1.4mm}}
\put(3,0){\rule{2.6mm}{2.6mm}}
\put(6,63){\rule{2.6mm}{2.6mm}}
\put(6,57){\framebox(2.6,2.6){}}
\put(6,54){\framebox(2.6,2.6){}}
\put(6,51){\framebox(2.6,2.6){}}
\put(6,48){\framebox(2.6,2.6){}}
\put(6,45){\framebox(2.6,2.6){}}
\put(6,42){\framebox(2.6,2.6){}}
\put(6,39){\framebox(2.6,2.6){}}
\put(6,36){\framebox(2.6,2.6){}}
\put(6,27){\framebox(2.6,2.6){}}
\put(6,24){\framebox(2.6,2.6){}}
\put(6,21){\framebox(2.6,2.6){}}
\put(6,18){\framebox(2.6,2.6){}}
\put(6,15){\framebox(2.6,2.6){}}
\put(6,12){\framebox(2.6,2.6){}}
\put(6,9){\framebox(2.6,2.6){}}
\put(6,6){\framebox(2.6,2.6){}}
\put(6,0){\rule{2.6mm}{2.6mm}}
\put(9,63){\rule{2.6mm}{2.6mm}}
\put(9,57){\framebox(2.6,2.6){}}
\put(9,51){\framebox(2.6,2.6){}}
\put(9,36){\framebox(2.6,2.6){}}
\put(9,27){\framebox(2.6,2.6){}}
\put(9,21){\framebox(2.6,2.6){}}
\put(9,6){\framebox(2.6,2.6){}}
\put(9,0){\rule{2.6mm}{2.6mm}}
\put(12,63){\rule{2.6mm}{2.6mm}}
\put(12,57){\framebox(2.6,2.6){}}
\put(12,51){\framebox(2.6,2.6){}}
\put(12,45){\framebox(2.6,2.6){}}
\put(12,36){\framebox(2.6,2.6){}}
\put(12,27){\framebox(2.6,2.6){}}
\put(12,21){\framebox(2.6,2.6){}}
\put(12,15){\framebox(2.6,2.6){}}
\put(12,6){\framebox(2.6,2.6){}}
\put(12,0){\rule{2.6mm}{2.6mm}}
\put(15,63){\rule{2.6mm}{2.6mm}}
\put(15,57){\framebox(2.6,2.6){}}
\put(15,51){\framebox(2.6,2.6){}}
\put(15,48){\framebox(2.6,2.6){}}
\put(15,45){\framebox(2.6,2.6){}}
\put(15,42){\framebox(2.6,2.6){}}
\put(15,36){\framebox(2.6,2.6){}}
\put(15,27){\framebox(2.6,2.6){}}
\put(15,21){\framebox(2.6,2.6){}}
\put(15,18){\framebox(2.6,2.6){}}
\put(15,15){\framebox(2.6,2.6){}}
\put(15,12){\framebox(2.6,2.6){}}
\put(15,6){\framebox(2.6,2.6){}}
\put(15,0){\rule{2.6mm}{2.6mm}}
\put(18,63){\rule{2.6mm}{2.6mm}}
\put(18,57){\framebox(2.6,2.6){}}
\put(18,48){\framebox(2.6,2.6){}}
\put(18,45){\framebox(2.6,2.6){}}
\put(18,36){\framebox(2.6,2.6){}}
\put(18,27){\framebox(2.6,2.6){}}
\put(18,18){\framebox(2.6,2.6){}}
\put(18,15){\framebox(2.6,2.6){}}
\put(18,6){\framebox(2.6,2.6){}}
\put(18,0){\rule{2.6mm}{2.6mm}}
\put(21,63){\rule{2.6mm}{2.6mm}}
\put(21,57){\framebox(2.6,2.6){}}
\put(21,36){\framebox(2.6,2.6){}}
\put(21,27){\framebox(2.6,2.6){}}
\put(21,6){\framebox(2.6,2.6){}}
\put(21,0){\rule{2.6mm}{2.6mm}}
\put(24,63){\rule{2.6mm}{2.6mm}}
\put(24,57){\framebox(2.6,2.6){}}
\put(24,54){\framebox(2.6,2.6){}}
\put(24,51){\framebox(2.6,2.6){}}
\put(24,48){\framebox(2.6,2.6){}}
\put(24,45){\framebox(2.6,2.6){}}
\put(24,42){\framebox(2.6,2.6){}}
\put(24,39){\framebox(2.6,2.6){}}
\put(24,36){\framebox(2.6,2.6){}}
\put(24,27){\framebox(2.6,2.6){}}
\put(24,24){\framebox(2.6,2.6){}}
\put(24,21){\framebox(2.6,2.6){}}
\put(24,18){\framebox(2.6,2.6){}}
\put(24,15){\framebox(2.6,2.6){}}
\put(24,12){\framebox(2.6,2.6){}}
\put(24,9){\framebox(2.6,2.6){}}
\put(24,6){\framebox(2.6,2.6){}}
\put(24,0){\rule{2.6mm}{2.6mm}}
\put(27,63){\rule{2.6mm}{2.6mm}}
\put(27,0){\rule{2.6mm}{2.6mm}}
\put(30,63){\rule{2.6mm}{2.6mm}}
\put(30,60){\rule{2.6mm}{2.6mm}}
\put(30,57){\rule{2.6mm}{2.6mm}}
\put(30,54){\rule{2.6mm}{2.6mm}}
\put(30,51){\rule{2.6mm}{2.6mm}}
\put(30,48){\rule{2.6mm}{2.6mm}}
\put(30,45){\rule{2.6mm}{2.6mm}}
\put(30,42){\rule{2.6mm}{2.6mm}}
\put(30,39){\rule{2.6mm}{2.6mm}}
\put(30,36){\rule{2.6mm}{2.6mm}}
\put(30,33){\rule{2.6mm}{2.6mm}}
\put(30,30){\rule{2.6mm}{2.6mm}}
\put(30,27){\rule{2.6mm}{2.6mm}}
\put(30,24){\rule{2.6mm}{2.6mm}}
\put(30,21){\rule{2.6mm}{2.6mm}}
\put(30,18){\rule{2.6mm}{2.6mm}}
\put(30,15){\rule{2.6mm}{2.6mm}}
\put(30,12){\rule{2.6mm}{2.6mm}}
\put(30,9){\rule{2.6mm}{2.6mm}}
\put(30,6){\rule{2.6mm}{2.6mm}}
\put(30,3){\rule{2.6mm}{2.6mm}}
\put(30,0){\rule{2.6mm}{2.6mm}}
\end{picture}
\caption{The connected family for \(n=2\). Solid squares are the outer frame, hollow squares are the two copies of \(M\), and small solid squares are the single-cell connectors. Blank positions are absent coarse blocks.}\label{fig:family}\end{figure}

For the ordinary upper bound, choose two diagonal corners per frame block and two extreme exceptions; place the 74-vertex witness in every module and two diagonal corners in every connector. The two remaining connector corners are its northwest and southeast corners. The former is adjacent to the northeast corner of the frame block immediately west, and the latter to the translated selected vertex \((0,5)\) of the module immediately east. All other connector vertices are covered by its two selected diagonal corners. The count is

\[
\gamma(G(H_n))\leq 2(20n+22)+2+76n=116n+46.
\]
For the independent lower bound, the interface lemma forces at least 75 selected vertices in each module. The remainder contains 21n+22 coarse blocks and therefore 4(21n+22) ports. At most \(n\) of these ports can be dominated from a module: at each cut the three crossing fine edges join two corners and one midpoint, so only the midpoint in the remainder is a port that a module vertex can cover. Every selected vertex in the remainder covers at most two remainder ports. Thus

\[
i(G(H_n))\geq 75n+2(21n+22)-\lfloor n/2\rfloor=117n+44-\lfloor n/2\rfloor.
\]
Subtracting gives $i-\gamma\geq\lceil n/2\rceil-2$, unbounded for fixed width 11. For $n\geq5$ this bound is positive. We do not assert exact minima for H\_n.

The perimeter is connected. Each module is connected: the nine added cells form a connected set attached to the perimeter at \((1,2)\). The vacant rows between modules and vacant column to their east prevent additional contacts with the frame. The connectors join each module to the left perimeter, so \(H_n\) is connected. Each ring is connected and every coarse adjacency supplies fine edges; therefore \(G(H_n)\) is connected.

\subsection*{Further exact framed classes and finite censuses}
For every complete-frame 3-by-h mask with $h\geq3$, both diagonal orientations have unique extrema: every interior center-column block has its left and right neighbors, while boundary columns and boundary rows supply the required predecessors and successors. Thus the framed-mask recognition theorem applies. For $h\geq5$ the aspect-ratio obstruction excludes every +1 staircase, giving $\gamma=i=2B+2$. For h=3,4 an eligible staircase contains every interior center-column block. Hence $\gamma=i=2B+1$ precisely for the full rectangle, and 2B+2 otherwise.

All 16 framed 4x4 masks and all 64 framed 4x5 masks are connected and have exact minima recorded. Of the 512 framed 5x5 masks, 496 are connected; the other 16 consist of a frame component and an isolated central C8. The only possible disconnected coarse cell is (2,2), with all four axial neighbors deleted. Removing it gives one of the classified connected masks; additivity supplies the extra minimum 3 for both modes. These results concern exact minimum sizes, not complete optimum-count enumeration. The recorded finite certificates and analytic deductions are separate from the independently exported theorem targets.

\section*{5. Proof data and reproducibility}
The analytic arguments above are accompanied by formal proofs and exact finite certificates. The \href{https://github.com/TimurAutomation/domination-in-perforated-grids/tree/v1.0.0}{original research repository} preserves the original statement and proof files. The revised unified snapshot contains the separate statement file \emph{ChallengeAll.lean}, proof root \emph{SolutionAll.lean}, and the verification supplement, which records exact inputs, permitted axioms, kernel verdicts and version distinctions. In particular the finite calculations are not being presented as purely analytic arguments.
 \section*{6. Related work and scope}
Bickle's conjecture and diagonal construction for the finite Sierpinski carpet graph are recorded in \cite{bickle}. The original exact theorem has already been solved independently \cite{iis,lts}; we do not claim priority for it.

Domination and independent domination of unperforated grids have been studied in \cite{goncalves,crevals}. Mertens's transfer algorithm \cite{mertens} counts dominating subsets by cardinality in several regular unperforated grid families. Related octagonal graphs use a different geometry \cite{octagonal}. Extended supergrid graphs have also been studied \cite{hung}. The general transfer and finite elimination methods are established techniques. The new results here concern the specified periodically centre-deleted blocks and their masks. The staircase characterization and fixed-width separation concern this specific perforated graph family. The literature comparison is limited to the accessible sources.

\section*{7. Conclusion}
Ordinary and independent domination agree on several structured classes but not on arbitrary masks, even for connected graphs with a complete exterior frame and fixed width. The connected family shows that even a fixed width and a complete frame cannot bound the difference between the two domination numbers.

\section*{Acknowledgments}
This work was carried out with substantial assistance from GPT-6.2. No independent human peer review is claimed.

\end{document}